\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.16in,top=1.04in,bottom=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Sayed Barez},pdftitle={Stable cancellation and the Russell cubic}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\OO}{\mathrm O}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.05em:\kern.05em#1}}
\title{\vspace{-1.1cm}\bfseries Stable cancellation and the Russell cubic}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
Let $R$ be the Russell cubic $x+x^2y+z^2+t^3=0$ over a field of characteristic zero. We construct a polynomial isomorphism $R\times\A^3\simeq\A^6$ preserving the parameter $t$ for a specified morphism $\A^6\to\A^1$. The construction works for every odd exponent in place of $3$. Over $\C$ it extends to a sum of $n$ squares with $n\equiv1\pmod4$ after adjoining $n+2$ variables. We first construct an isomorphism away from $t=0$ and control it along a section of the added affine space. A change of the transverse coordinates then extends the isomorphism across the special fiber. We deduce a nonpolynomial retract in four variables and construct algebraic actions of reductive groups on affine spaces which remain topologically nonlinearizable after adding any linear representation.
\end{abstract}

\section{Introduction}

Write $k^{[d]}$ for a polynomial ring in $d$ variables over $k$. The stable cancellation question asks whether $A^{[r]}\simeq k^{[d+r]}$ for some $r\geq1$ forces $A\simeq k^{[d]}$. We consider the case $d=3$ in characteristic zero. For the coordinate ring $A$ of the Russell cubic we obtain
\[
              A^{[3]}\simeq k^{[6]},\qquad A\not\simeq k^{[3]}.
\]
The second assertion follows from the Makar-Limanov invariant. The first is a special case of a relative isomorphism.

Let $z=(z_1,\ldots,z_n)$, write $z^2=\sum_{i=1}^n z_i^2$, and define
\[
 f_n(x,y,z)=x+x^2y-z^2,\qquad
 X_{e,n}=\{(x,y,z,t)\in\A^{n+3}\mid f_n(x,y,z)=t^e\}.
\]
The structure morphism is projection to $t$. Replacing $(x,y)$ by $(-x,-y)$ identifies $R$ with $X_{3,1}$. Eliminating $t$ identifies $X_{1,n}$ with $\A^{n+2}$ over the line via $f_n$.

\begin{theorem}[Relative stabilization]\label{thm:main}
Let $e\geq3$ be odd and $n\geq1$ satisfy $n\equiv1\pmod4$. Over $\C$ there is an isomorphism over $\A^1_t$
\[
       X_{e,n}\times\A^{n+2}\ \simeq\
       X_{1,n}\times\A^{n+2}\ \simeq\ \A^{2n+4}.
\]
For $n=1$ this holds over every field of characteristic zero.
\end{theorem}

For the cubic the isomorphism takes the function $t$ to $f_1$ in three of the six affine coordinates. We do not determine whether one or two added variables suffice. In particular, the one-variable cancellation question for affine three-space remains separate.

\paragraph{Relation to earlier work.}
Kaliman and Makar-Limanov \cite{KML} distinguish the threefolds $X_{e,1}$ from affine space. Dubouloz \cite{Dub} computed the trivial Makar-Limanov invariant of the cylinder over the cubic. Poloni \cite{Pol} proved flexibility of that cylinder. Huang \cite[Theorem~1.8]{Huang} obtained a biholomorphism $R(\C)\times\C^4\simeq\C^7$. The isomorphism of Theorem~\ref{thm:main} is algebraic.

Venegas and Venegas \cite[Examples~1.12 and~2.6]{Ven} state a one-variable isomorphism for a family including $R$. Example~2.6 gives no construction, and we could not verify the assertion in the references cited there. Asok, Dubouloz, Wendt and Wittich \cite[Question~1 and p.~8]{ADWW} record stable polynomiality of the cubic as open. Our argument is independent of the one-variable assertion. The characteristic-zero counterexamples of OpenAI \cite{OA} and Chitayat \cite{Chi} concern varieties of dimension at least four and use a single added variable.

\paragraph{Consequences.}
A $k$-algebra retract of $B$ is a $k$-algebra $A$ admitting maps $A\to B\to A$ with composite the identity. The given embedding of $R$ as a hypersurface leads to the sharp ambient dimension in the following result.

\begin{theorem}[Retracts]\label{thm:retract}
Over every field $k$ of characteristic zero the inclusion $R\hookrightarrow\A^4$ admits a regular retraction. Every $k$-algebra retract of $k^{[N]}$ is a polynomial algebra if and only if $N\leq3$.
\end{theorem}

\begin{theorem}[Group actions]\label{thm:group}
Every nontrivial complex reductive algebraic group admits a faithful algebraic action on some complex affine space which is not topologically conjugate to a linear action, even after taking the product with any finite-dimensional linear representation.
\end{theorem}

\paragraph{Proof strategy.}
Over $t\ne0$ we express the stabilized family as a quadric with free parameters. On one graph those parameters recover the original coordinates. This lets us prescribe a formal orthogonal change on the graph while using independent variables to keep the change invertible off it. A polynomial formula for orthogonal transvections preserves the quadratic form exactly throughout the approximation. We begin with the extension argument that explains why control on the graph suffices.

\section{Extension along a graph}\label{sec:graph}

Let $X=\Spec A$ and $Y=\Spec B$ be integral affine varieties over a field $k$, with maps to $\A^1_t$ for which $t$ is nonzero and not a unit in either ring. Write $X^*$ and $Y^*$ for the loci $t\ne0$. A hat denotes $t$-adic completion. We use $O(t^j)$ for membership in $t^j$ times the relevant completed module, also for negative $j$ after inverting $t$.

\begin{lemma}\label{lem:graph}
Let $B$ be a polynomial ring over $k$ and let
\[
 (F,G)\colon X^*\times\A^\ell\longrightarrow Y^*\times\A^\ell
\]
be an isomorphism over the punctured line. Suppose there is a section $\sigma\in A^\ell$ such that both $\phi(p)=F(p,\sigma(p))$ and $g(p)=G(p,\sigma(p))$ extend regularly over $X$. If $\phi$ induces an isomorphism on the scheme fibers at $t=0$, there is an isomorphism $X\times\A^\ell\simeq Y\times\A^\ell$ over the line.
\end{lemma}

\begin{proof}
We make two changes of coordinates. The first identifies the formal graphs of the sections. The second makes the linear map between their transverse directions invertible at $t=0$.

\smallskip\noindent\textit{The transverse matrix.}
Since $t$ is a nonzerodivisor, the consecutive graded pieces of the $t$-adic filtration are copies of the quotient modulo $t$. Induction gives $B/t^jB\simeq A/t^jA$ via $\phi^*$ for all $j\ge1$. Put $\Phi=\widehat\phi^*$ and $\rho=\Phi^{-1}(g)\in\widehat B^\ell$. In a vector of variables $u$ write
\begin{equation}\label{eq:linear}
  G(p,\sigma+u)-\rho(F(p,\sigma+u))=C(p)u+O((u)^2)
\end{equation}
over $\widehat A[1/t]$.

Here and below a substitution of a completed element is taken coefficient by coefficient. Indeed, fix algebra generators of $B$. Their pullbacks by $F(p,\sigma+u)$ have constant terms in $A$, and the coefficients of positive degree in $u$ have denominators bounded by a common $t^d$. Increase $d$ to include the components of $G$. In a product, at most $j$ factors can contribute positive degree to a term of degree $j$. Thus the degree-$j$ map on $B$ takes $t^aB$ into $t^{a-dj}A$, with the same estimate on completions. This proves existence, multiplicativity and continuity in each degree. The constant term on the left of \eqref{eq:linear} vanishes by construction.

Let $(F',G')$ be the inverse on the punctured line. Substituting $g$ on the source graph in the inverse identities shows that $F'(y,\rho(y))$ induces $\Phi^{-1}$ and $G'(y,\rho(y))=\sigma(F'(y,\rho(y)))$. Indeed these assertions become the inverse identities after applying $\Phi$ and inverting $t$, and $\widehat B$ has no $t$-torsion. Consequently
\[
  G'(y,\rho(y)+v)-\sigma(F'(y,\rho(y)+v))
       =D(y)v+O((v)^2).
\]
Substitute $y=F(p,\sigma+u)$ and take $v$ to be the left side of \eqref{eq:linear}. This composition is legitimate modulo $(u)^2$ by the coefficient estimate. Its value is $u$, so $\Phi(D)C=I$. In particular $C$ is invertible over $\widehat A[1/t]$.

\smallskip\noindent\textit{An algebraic basis.}
Transfer $C$ to $C_Y=\Phi^{-1}(C)$. Choose $h\ge0$ bounding the poles of $C_Y$ and $C_Y^{-1}$. Then
\[
 t^h\widehat B^\ell\subseteq C_Y\widehat B^\ell
              \subseteq t^{-h}\widehat B^\ell.
\]
Inside $t^{-h}B^\ell$ take the inverse image $L$ of the middle module under completion. The quotient between the outer modules is unchanged by completion, since it is killed by $t^{2h}$. Thus $L$ is finite, $\widehat L=C_Y\widehat B^\ell$ by exactness of completion, and $L[1/t]=B[1/t]^\ell$. The flat maps to $\widehat B$ and $B[1/t]$ are jointly faithfully flat. Indeed $\widehat B/t\widehat B=B/tB$ accounts for all primes containing $t$. Hence $L$ is finite projective by descent. By Quillen--Suslin \cite{QS,Su}, it is free. Writing a basis in columns gives a matrix $N$ with
\begin{equation}\label{eq:basis}
    N\in\GL_\ell(B[1/t]),\qquad N^{-1}C_Y\in\GL_\ell(\widehat B).
\end{equation}
Both $N$ and $N^{-1}$ have entries in $t^{-h}B$, by the two lattice inclusions.

\smallskip\noindent\textit{Rescaling.}
Increase $d$ to at least $h$, choose $r>2d+h$, and lift $\rho\bmod t^{r+h+1}$ to $\rho_0\in B^\ell$. Define on the punctured line
\begin{equation}\label{eq:scale}
  q=\sigma(p)+t^r U,\qquad y=F(p,q),\qquad
  V=N(y)^{-1}t^{-r}\bigl(G(p,q)-\rho_0(y)\bigr).
\end{equation}
The map $(p,U)\mapsto(y,V)$ is an isomorphism there by the two invertible changes of the added variables.

In the completion of $A[U]$ we have $y=\phi(p)+O(t^{r-d})$ on each generator. Every term of degree $j\ge2$ in \eqref{eq:linear}, after rescaling and dividing by $t^r$, has order at least $j(r-d)-r>h$. These orders tend to infinity. Replacing $\rho$ by $\rho_0$ changes the divided expression by $O(t^{h+1})$, since $y$ is regular. Therefore
\[
\begin{aligned}
 t^{-r}\bigl(G(p,q)-\rho_0(y)\bigr)&=C(p)U+O(t^{h+1}),\\
 N(y)^{-1}-N(\phi(p))^{-1}&=O(t^{r-d-h}).
\end{aligned}
\]
As $C=O(t^{-h})$ and $r-d-2h>0$, we obtain
\[
              V=\Phi(N^{-1}C_Y)U+O(t).
\]
The matrix in this formula is invertible by \eqref{eq:basis}. Regularity in the completion implies regularity in $A[U]$ for these expressions. Indeed, for a fraction $a/t^s$ this follows by testing $a$ modulo $t^s$ in $A[U]$.

The resulting polynomial map is an isomorphism on the zero fiber. Its pullback $B[V]\to A[U]$ is injective since it becomes so after inverting $t$. For any $a\in A[U]$, some $t^j a$ lies in the image. If $j>0$, injectivity modulo $t$ forces its preimage to be divisible by $t$. Canceling these factors successively proves surjectivity.
\end{proof}

\section{A quadric chart with free parameters}\label{sec:chart}

Work over $k=\C$ or, when $n=1$, over any field of characteristic zero. We use the same chart on both sides of Theorem~\ref{thm:main}.
The defining polynomials of $X_{e,n}$ and its central fiber are primitive and linear in $y$, hence irreducible. Smoothness follows since $x^2$ and $1+2xy$ cannot vanish simultaneously. Use $u=t^e$ on the source and $u=t$ on the target. The integer $e$ is odd and at least three. Take free variables $w\in k^n,\xi,P\in k$ and put
\[
 b=z+xw,\qquad v=1+xy+2z\cdot w+xw^2,\qquad d_0=y-w^2 ,
\]
where squares of vectors mean the sum of their squared entries. Set $M=(x,v,b)$, $Q(x,v,b)=xv-b^2$. We have
\[
 Q(M)=u,\qquad x d_0+2 b\cdot w=v-1 .
\]
Over the punctured line use the parameters
\[
           C=(d_0,w)+(\xi/u)(v,-b/2),\qquad P .
\]

They are free over the quadric, with inverse
\[
 \begin{aligned}
   \xi&=x C_0+2 b\cdot C_{\rm vec}-(v-1),\\
   (d_0,w)&=C-(\xi/u)(v,-b/2),\qquad
   z=b-xw,\quad y=d_0+w^2 .
 \end{aligned}
\]
Indeed the right sides recover $v$ and the hypersurface equation by the two preceding identities. Replace the free parameters by $p_0=(P,C_0,C_{\rm vec}+b)$. On our chosen graph
\[
                w=0,\quad \xi=0,\quad P=x
\]
we have $M=(x,1+xy,z)$ and $p_0=(x,y,z)$. All original coordinates are therefore available on the graph as values of free parameters, together with $t$.

\section{An orthogonal transformation on the graph}\label{sec:formal}
Work in the $t$-adic completion of the source ring on this graph, with $u=t^e$. Let $B$ be the polar form of $Q$, so $B(m,m)=2Q(m)$. Put $D=(1,-y,0)$, so $Q(D)=-y$ and $B(M,D)=1$. Define
\[
 r_s=\frac{1+\sqrt{1+4ys}}2\quad(s=u,t),\qquad
 E=\frac{M-(u/r_u)D}{2r_u-1},\qquad N=D+yE .
\]
The square roots are taken with constant term one. From $r_s^2-r_s=ys$ we find $Q(E)=Q(N)=0$ and $B(E,N)=B(E,D)=1$. Indeed $Q(M-\lambda D)=u-\lambda-y\lambda^2$. Hence for
\[
             M_s=r_s E+(s/r_s)N
\]
we have $M_u=M$, $Q(M_s)=s$, $B(M_s,D)=1$. Since $u\in(t^3)$, we have $E=M+O(t^3)$, $N=D+yM+O(t^3)$ and $r_t=1+yt+O(t^2)$. Hence
\begin{equation}\label{eq:jet}
     M_t=M+t(D+2y M)+O(t^2),\qquad (M_t)_2=1+y(M_t)_1 .
\end{equation}

\paragraph{A perpendicular vector.}
We construct $H$ perpendicular to $E,N$ with $Q(H)=-1$. Write
$E=(X,1+yX,(s,Z))$ where $s$ now denotes one coordinate of the last vector. Construct a skew-symmetric matrix $J_y$ of size $n-1$ with $J_y^2=4y I$. On each block of four coordinates use the matrices $A,B_0$ of left multiplication by the quaternion units $i,j$ on the basis $1,i,j,k$. They anticommute, are skew-symmetric and square to $-I$. Take $(y-1)A+\sqrt{-1}(y+1)B_0$ on that block. These relations give $J_y^2=((y+1)^2-(y-1)^2)I=4yI$. For $n=1$ the block is empty. Set
\[
                   H=(2s,2ys,(1+2yX,J_y Z)).
\]
Then $B(H,D)=B(H,E)=0$ by substitution and skew-symmetry, and
\[
          Q(H)=4ys^2-(1+2yX)^2+4y Z^2=-1
\]
by $s^2+Z^2=X+yX^2$. Thus $E,N,H$ span a nondegenerate orthogonal direct summand with form $ab-c^2$ on the coefficients $a,b,c$.

\paragraph{Exchanging the isotropic lines.}
For $L$ isotropic and $B(L,H)=0$ consider the transvection
\[
 U(L,H;\alpha)m=m+\alpha B(m,L)H-\alpha B(m,H)L
                              -\alpha^2 Q(H)B(m,L)L .
\]
Expansion shows this preserves $Q$ and adds parameters on composition. Adding a multiple of $L$ to $H$ has no effect. For $L=E,N$ it is the identity on the complementary summand. Under the identification
\[
                  a E+b N+c H\ \longleftrightarrow\
                         \begin{pmatrix}a&c\\ c&b\end{pmatrix},
\]
the two transvections are respectively congruences by the upper and lower elementary matrices of parameter $\alpha$. For example the first takes $(a,b,c)$ to $(a+2\alpha c+\alpha^2 b,b,c+\alpha b)$.

Write $m=(e-1)/2$ and put
\[
        W(\lambda)=U(E,H;\lambda)U(N,H;-\lambda^{-1})U(E,H;\lambda).
\]
This is congruence by the matrix with rows $(0,\lambda),(-\lambda^{-1},0)$. The following two choices of $T$ give the exact equality $t^{-m}T M=M_t$ after inverting $t$ in the completion.
\[
\begin{array}{lll}
 e=4a+1: & \eta=t^a\sqrt{r_t/r_u}, & T=W(\eta)W(-1),\\
 e=4a-1: & \eta=t^{-a}\sqrt{r_t r_u}, & T=W(\eta).
\end{array}
\]
Indeed in the first case the two coefficients $(r_u,u/r_u)$ go to $(\eta^2 r_u,\eta^{-2}u/r_u)$ before the scalar factor. In the second they go to $(\eta^2u/r_u,\eta^{-2}r_u)$. Multiplication by $t^{-m}$ gives $(r_t,t/r_t)$ in both cases. The exchange in the second line handles the cubic $e=3$.

\section{Polynomial approximation inside the orthogonal group}\label{sec:lift}

Let $A=k[X_{e,n}]$ and let $p_0$ stand for the $n+2$ independent parameters of Section~\ref{sec:chart}. Evaluation on the graph gives a surjection
\[
  k[t,p_0]\longrightarrow A,\qquad p_0\longmapsto(x,y,z).
\]
Write $\epsilon$ for its extension after inverting $t$. The coefficients of a formal isometry can be approximated using this map, but truncating its entries separately may destroy orthogonality. The following construction keeps the quadratic form fixed as a polynomial identity.

\begin{lemma}\label{lem:lift}
Suppose $L,H\in\widehat A^{n+2}$, $Q(L)=B(L,H)=0$, and the entries of $L$ generate the unit ideal. Let $\alpha\in\widehat A[1/t]$. For every integer $s\ge1$ there is a matrix $U_0\in\OO(Q,k[t,t^{-1},p_0])$ such that
\[
             \epsilon(U_0)-U(L,H;\alpha)\in t^s\operatorname{Mat}_{n+2}(\widehat A).
\]
The assertion also holds for finite products of such transvections.
\end{lemma}

\begin{proof}
Fix a constant isotropic vector $f$. For completely unrestricted vectors $l,h$ put
\begin{equation}\label{eq:polylift}
 d=B(l,f),\qquad P=d l-Q(l)f,\qquad K=d^2 h-B(P,h)f .
\end{equation}
Then $Q(P)=d^2Q(l)-dQ(l)B(l,f)=0$, $B(P,f)=d^2$, and $B(P,K)=0$. Thus $U(P,K;\beta)$ is a polynomial orthogonal matrix for arbitrary $l,h,\beta$. Its inverse is obtained by negating $\beta$. On substituting the prescribed $L,H$, the two vectors specialize to $dL,d^2H$. The transvection formula now gives
\[
                 U(P,K;\beta)=U(L,H;d^3\beta).
\]
This identity requires no division by $d$.

Take for $f_i$ the first two coordinate vectors and the vectors $(1,1,e_j)$, where $e_j$ runs through the standard basis of $k^n$. They are isotropic and span the quadratic space. By nondegeneracy of $B$ and unimodularity of $L$, the elements $d_i=B(L,f_i)$ generate the unit ideal. The cubes do also, since no maximal ideal can contain all of them. Choose $c_i\in\widehat A$ with $\sum_i c_i d_i^3=1$. For each $f_i$ use \eqref{eq:polylift} and set $\beta_i=c_i\alpha$. The product of the resulting matrices on the prescribed inputs equals $U(L,H;\alpha)$ by additivity in the parameter.

Finally approximate $L,H$ and all $\beta_i$ by vectors and scalars over $k[t,t^{-1},p_0]$. This is possible to any order after multiplying each entry by a power of $t$ and using surjectivity modulo each $t^j$. Keep a fixed bound on the poles. A finite product of polynomial expressions is continuous for these approximations, since each term in a difference contains one approximation error and only finitely many other factors of bounded pole order. This proves the assertion for the stated order $s$ and for products.
\end{proof}

\section{The isomorphism and the retraction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $B(E,N)=1$, both isotropic vectors of Section~\ref{sec:formal} are unimodular. Apply Lemma~\ref{lem:lift} to the product $T$ constructed there.
Take an orthogonal matrix $T_0(t,p_0)$ approximating $T$ modulo $t^{m+3}$ on the graph. On the punctured line apply
\[
                    M'=t^{-m}T_0(t,p_0)M
\]
keeping $p_0$ fixed. Its quadratic value is $t^{-2m}t^e=t$ and it has an inverse over that line since the parameters are independent. Write $p_0=(P,Y,Z)$ and $M'=(x',v',b')$. Change the free parameters over the new quadric to
\[
                P'=P,\quad C'_0=Y,\quad C'_{\rm vec}=Z-b'+2tY b'.
\]
This is an invertible triangular change over the target quadric. Apply the inverse chart formulas of Section~\ref{sec:chart} with $u=t$.

On the graph $M'\equiv M_t\bmod t^3$. Formula~\eqref{eq:jet} gives $b'=z+2tyz+O(t^2)$ and $v'=1+yx'+O(t^3)$. Hence $C'=(y,0)+O(t^2)$ and
\[
          \xi'=x'y+2b'\cdot C'_{\rm vec}-(v'-1)=O(t^2).
\]
Thus division by $t$ in the inverse chart gives $(d'_0,w')=(y,0)+O(t)$. All graph coordinates are regular and the base map is the identity modulo $t$. Here the orders are measured in the completion. As in the proof of Lemma~\ref{lem:graph}, divisibility in the completion removes the same powers of $t$ in $A$ itself. Thus on the special fiber $z'=b'-x'w'=z$ and $y'=d'_0+(w')^2=y$, while $x'=x$.

The target $X_{1,n}$ has polynomial coordinate ring and the two central fibers are identical. Lemma~\ref{lem:graph} now applies with $\ell=n+2$ and $\sigma=(0,0,x)$ in the coordinates $(w,\xi,P)$. When $n=1$ the quaternion blocks are absent. The whole construction can be made over $\Q$, then extended to any field of characteristic zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:retract}]

For $n=1$ these threefolds are not affine space by the Kaliman--Makar-Limanov invariant computation \cite{KML}. Over $\C$ the invariant is $\C[x]$ up to choice of signs, while on a polynomial ring it consists of constants by translations. An isomorphism over any characteristic-zero field would descend, together with its inverse, to a finitely generated field over $\Q$ admitting an embedding into $\C$.

Let $A=k[R]\simeq k[X_{3,1}]$. Theorem~\ref{thm:main} gives maps $i:A\to k^{[6]}$ and $r:k^{[6]}\to A$ with $ri=1$, using inclusion and evaluation of the added variables at zero. For the defining quotient $\pi:k^{[4]}\to A$, lift $r$ to a homomorphism $\tilde r:k^{[6]}\to k^{[4]}$ by choosing preimages of the six values of the generators. Then $\tilde r i$ splits $\pi$. This gives a retraction of the specified closed embedding. Composing with the coordinate projections gives a nonpolynomial retract for every $N\ge4$. For $N=3$ the assertion is Nagamine's theorem \cite[Theorem~2.5]{Nag}. Every retract in fewer variables is also a retract in three variables.
\end{proof}

\section{An obstruction to topological linearization}

We use a fixed locus calculation from Huang's holomorphic construction \cite[Lemma~4.2 and Theorem~4.3]{Huang}. Theorem~\ref{thm:main} allows us to work with algebraic actions.
For $l\ge2$ the smooth surface
\[
                      S_l=\{x+x^2 y=t^l\}
\]
has fundamental group $\Z/l\Z$. Indeed its line $x=t=0$ has complement $\C^*\times\C$ in coordinates $x,t$. A tubular neighborhood of the line is contractible and its punctured part retracts to a meridian. On $y=0$ that meridian maps by $x=t^l$ to $l$ times the generator, proving the assertion by van Kampen.

For any subgroup a conjugacy must identify its fixed sets. Taking a product with a linear action adds a vector space to each fixed set as a Cartesian factor. A fixed set of a linear action is a vector space. Thus a nontrivial fundamental group of a nonempty fixed set obstructs topological linearization after every such product.

\begin{proof}[Proof of Theorem~\ref{thm:group}]
\textit{Tori.} On $X_{e,1}$ use the weights $(2e,-2e,e,2)$ in the order $x,y,z,t$ and give the three extra coordinates of Theorem~\ref{thm:main} weight one. There is just one torus fixed point, while its order-two subgroup has fixed set $S_e$. This gives the theorem for a one-dimensional torus. Use the first factor for a higher-dimensional torus and add one coordinate for each of the other basis characters to achieve faithfulness.

\smallskip\noindent\textit{Finite and disconnected groups.} A cyclic group of odd prime order $p$ can act through the preceding torus with $e=p$, fixing $x,y,z$ and moving $t$ and all added coordinates. Its fixed set is $S_2$. For $p=2$ use $e=3$ as above. Call these spaces $A_P$ for the respective prime-order subgroups $P$ of a finite group $F$. For each $P$ take
\[
     \{f:F\to A_P\mid f(gp)=p^{-1}f(g)\text{ for }g\in F,\ p\in P\}
\]
with left translation on functions. This is affine space by evaluation on representatives for $F/P$. Its $H$-fixed set for $H\le F$ is a product indexed by $H\backslash F/P$ of the sets $A_P^{g^{-1} H g\cap P}$, since these are precisely the consistency conditions on the representative values.

Take the product over all prime-order subgroups and add a faithful linear representation. Every nonidentity subgroup $H$ contains some $P$, so for the identity double coset in that factor one sees the nontrivial fundamental group. All other fixed-set factors are nonempty and connected. This proves the theorem for every nontrivial finite group. For a disconnected reductive group pull back the construction along the map to its component group and add a faithful representation. Its full fixed locus is the product of the component group fixed locus with a vector space, so it retains the obstruction.

\smallskip\noindent\textit{Connected noncommutative reductive groups.} Such a group $G$ has a simple Lie algebra factor $\mathfrak s$ of its derived algebra preserved under conjugation. We need a nontrivial orthogonal representation with no invariant vectors and dimension $n\equiv1\bmod4$. In $\operatorname{Sym}^m\mathfrak s$ take the Cartan component of highest weight $m\theta$ for the highest root $\theta$ and $m>0$. It occurs once since the highest weight line is unique. It is self-dual since the longest Weyl element sends $\theta$ to $-\theta$, so the symmetric pairing induced by the Killing form restricts nondegenerately by complete reducibility and multiplicity one.

By the Weyl dimension formula the dimension is
\[
          n=\prod_{\alpha>0}
          \left(1+m\frac{\langle\theta,\alpha^\vee\rangle}
                             {\langle\rho,\alpha^\vee\rangle}\right)
\]
with $\rho$ the half sum of the positive roots. Choose $m$ a positive multiple of $4\prod_{\alpha>0}\langle\rho,\alpha^\vee\rangle$. Each factor is then an integer congruent to one modulo four.

Use this representation on $z$ in $X_{e,n}$ after identifying its quadratic form with the sum of squares, keeping $x,y,t$ fixed. Choose a faithful representation without invariant vectors of dimension at least $n+2$, by discarding trivial summands and taking enough copies. Its product with $X_{e,n}$ is affine space by Theorem~\ref{thm:main} and has full fixed set $S_e$ times the origin. Varying the odd integer $e$ leaves the ambient dimension fixed. The orders of the fundamental groups of the fixed loci distinguish these actions pairwise.
\end{proof}

\end{document}